\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,array,graphicx,booktabs,microtype}
\usepackage[margin=27mm,headheight=14pt,headsep=14pt,footskip=27pt]{geometry}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\definecolor{pine}{HTML}{145E57}
\definecolor{charcoal}{HTML}{171D20}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\panel}[1]{\par\smallskip\noindent{\color{pine}\sffamily\bfseries #1}\par\nobreak\smallskip\noindent}
\newcommand{\heading}[1]{\section*{\color{pine}#1}\noindent}
\makeatletter
\def\ps@paper{\def\@oddhead{\small\sffamily\color{pine}THE FAE FIREHOUSE\hfil MATHEMATICS\quad /\quad GEOMETRY}\let\@evenhead\@oddhead\def\@oddfoot{\footnotesize\sffamily\color{pine}Reading edition 01\quad /\quad 1 January 2027\hfil The formula under the Star\quad /\quad \thepage}\let\@evenfoot\@oddfoot}
\makeatother
\hypersetup{pdftitle={The formula under the Star: Recognising a turn by distance},pdfsubject={Mathematics: reading edition},pdfauthor={}}
\begin{document}
\color{charcoal}
{\color{pine}\hrule height 1pt}\vspace{12pt}
{\fontsize{23}{27}\selectfont\bfseries The formula under the Star\par}
{\sffamily\large\color{pine}Recognising a turn by distance\par}
\medskip
\smallskip
{\small\textbf{Abstract.} Two sites on a registered line can have the same projection and still be many layers apart. We prove a converse for one calibrated integer motion. The direct distance $L$ and the distance $M$ to a reflection in a fixed plane recognise consecutive forward sites exactly when $3M^2-5L^2=30$. Four labelled ranges per site recover the registration, the order and the unique step index. A separate count of the children of two kinds of parent gives a combinatorial interpretation of both lengths. The calibration is a hypothesis, not a consequence of the projection.\par}
\medskip
\heading{Two observations without their order}
Here are two rows of squared distances to the same four labelled marks. One position looks exactly like the other from above. Which came first? More importantly, is anything missing between them?
\[
\begin{array}{c|rrrr}
 & A_0&A_1&A_2&A_3\\ \hline
\mathrm{I}&59538&59049&59055&59055\\
\mathrm{II}&963&900&906&906
\end{array}
\]
A numerical order alone cannot certify adjacency. To ask that question we must specify both a ruler and a rule of motion.

\panel{The ruler}
Use integer sites $p=(a,b,c)$ with squared distance $D(p,q)^2=3\|p-q\|_2^2$.
Choose the origin and the three standard basis vectors as marks, in that order. Put
\[
 n=(1,1,1),\qquad (u,v)=(a-b,b-c),\qquad d=a+b+c.
\]
Call $(u,v)$ the mark of a line and $d$ the rise. The line is parallel to $n$. Expansion gives
\[
 D(p,q)^2=2\big((\Delta u)^2+\Delta u\Delta v+(\Delta v)^2\big)+(\Delta d)^2.
\]
A mark and a rise recover at most one site: $3b=d-u+v$, $a=b+u$, $c=b-v$. Divisibility by three is necessary and sufficient. At a fixed mark, one whole diagonal changes the rise by three and has length three.

\panel{Why keep the old centre?}
The two parity classes of the eight unit-cube corners give two regular tetrahedra, our Star. Take spheres of radius $3/2$ in the metric $D$. Retain the origin sphere from an earlier observation and the three unit-vector spheres from the next one. Equal distances to the last three force coordinates $(t,t,t)$. Their equation gives $3t^2-2t+1=3/4$, so $t=1/6$ or $1/2$. The origin sphere adds $3t^2=3/4$, leaving $1/2$. Omitting a unit-vector sphere instead lets the corresponding coordinate change sign. The retained configuration selects a point. It does not yet tell us how to step.

\newpage
\heading{The calibration and the converse}
Use a second integer $e$. Require a linear update of $(d,e)$ with characteristic polynomial $X^2-8X+1$ and initial transition $(1,0)\mapsto(4,1)$. The first column, trace and determinant determine all four entries. Keeping the same mark then forces the site update:
\[
 \binom{d'}{e'}=\begin{pmatrix}4&15\\1&4\end{pmatrix}\binom{d}{e},
 \qquad p'=p+(d+5e)n.
\]
Equivalently the update multiplies $d+e\sqrt{15}$ by $4+\sqrt{15}$. This choice specifies the motion; many other motions preserve the mark.

\begin{theorem}[Two distances]
Fix any site of rise one with $e=0$ as the seed. On its marked line take sites $p,q$ with rises $0<x<y$. Let $L=D(p,q)$ and $M=D(p,q^*)$, where $q^*$ is the reflection of $q$ across the plane $d=0$ through the lowest tip of the origin cube. Then $p,q$ are successive forward sites, at a unique index, if and only if
\[
                         3M^2-5L^2=30.
\]
\end{theorem}
\begin{proof}
The mirror is fixed even when the seed changes. Its image $q^*=q-(2y/3)n$ preserves the mark and has rise $-y$. It need not be integral. The metric gives $L=y-x$, $M=y+x$, and hence
\[
 3M^2-5L^2=-2(x^2+y^2-8xy).
\]
The update has trace eight and determinant one. Thus consecutive rises start at $(1,4)$ and advance by $(x,y)\mapsto(y,8y-x)$. Substitution preserves $x^2+y^2-8xy$, initially $-15$, and preserves positive strict increase. This proves necessity.

For sufficiency suppose $x^2+y^2-8xy=-15$. At $x=1$ the equation is $(y-4)^2=0$. At $x\ge2$ we have
\[
 y(8x-y)=x^2+15>0,\qquad (y-x)(y-7x)=6x^2-15>0.
\]
It follows that $7x<y<8x$. The inverse pair $(8x-y,x)$ satisfies the same equation, with smaller positive first entry. Descent reaches $(1,4)$, and reversing the descent recovers the orbit. Strict increase fixes the index. The common mark and each rise fix the actual sites.
\end{proof}

\panel{Where this test fails without the hypotheses}
The seed $(1,1,-1)$ steps to $(2,2,0)$. The fixed plane gives $L=3$, $M=5$. Moving the plane to rise $h$ changes the second length to $|5-2h|$. The two incident cubes have lower tips at rises $-2$ and $1$; their test values are $198$ and $-18$, respectively. A local choice of mirror would reject a genuine step.

\newpage
\heading{Reading the two rows}
Subtract squared ranges before taking any square roots. In the labelled frame,
\[
 6(a,b,c)=(A_0-A_1+3,\ A_0-A_2+3,\ A_0-A_3+3).
\]
Indeed $A_0=3(a^2+b^2+c^2)$, and the first difference replaces $a$ by $a-1$. Apply the same subtraction on the other axes. Require divisibility by six and remeasure all four entries. Adding one to all entries preserves the differences but fails remeasurement. An overall rescaling of the survey is removed by multiplying squared ranges by three divided by the observed squared length of the first baseline.

The score $R=9+3A_0-A_1-A_2-A_3$ is $6d$. For the opening data we find
\[
\begin{array}{c|r|c|c|r}
 &R&\text{site}&\text{mark}&d\\ \hline
\mathrm{I}&1464&(82,81,81)&(1,0)&244\\
\mathrm{II}&186&(11,10,10)&(1,0)&31
\end{array}
\]
Row II comes first. The lengths are $213$ and $275$, giving $30$ in the test. Inverting the recurrence takes $(31,244)$ through $(4,31)$ to $(1,4)$. The earlier row is at index two. By contrast, rises $4$ and $217$ on the same line give the same direct length but a reflected length of $221$. They are not adjacent.

\heading{What the lengths count}
We specify the count model rather than assume that a picture determines it. Motivated by the two kinds of parent in a monotile substitution \cite{smith}, let an ordinary parent have seven ordinary children and one double child, and a double parent six ordinary children and one double child. A place counts once; a visit counts each component, twice at a double place.

Let $C_i,G_i$ be place counts at depth $i$ under an ordinary and a double root respectively. Then $C_0=G_0=1$, and
\[
 C_{i+1}=7C_i+G_i,\qquad G_{i+1}=6C_i+G_i.
\]
Set $C_{-1}=0$. Subtraction gives $G_i=C_i-C_{i-1}$ and $C_{i+1}=8C_i-C_{i-1}$. Each parent produces exactly one double child. Under an ordinary root there are $C_{i-1}$ double places, $G_i$ single places and $S_i=C_i+C_{i-1}$ visits. The same number $G_i$ has two meanings; the two populations need not coincide as labelled sets.

\newpage
\begin{proposition}[Two counts from one step]
At every index $i\ge0$ of the calibrated forward motion,
\[
 e_{i+1}=C_i,\qquad \frac{d_{i+1}-d_i}{3}=S_i,\qquad
 \frac{d_{i+1}+d_i}{5}=G_i.
\]
\end{proposition}
\begin{proof}
Maintain $e_i=C_{i-1}$ and $d_i=C_i-4C_{i-1}$. They hold at the seed. The update gives $e_{i+1}=d_i+4e_i=C_i$ and $d_{i+1}=4C_i-C_{i-1}=C_{i+1}-4C_i$. Subtract and add the successive rises to obtain the two quotients.
\end{proof}
\[
\begin{array}{c|rr|rr|rr}
 i&C_i&e_i&d_i&d_{i+1}&S_i&G_i\\\hline
 0&1&0&1&4&1&1\\
 1&8&1&4&31&9&7\\
 2&63&8&31&244&71&55\\
 3&496&63&244&1921&559&433
\end{array}
\]
For our observations the difference of the scores divided by $18$ gives $71$ visits; their sum divided by $30$ gives $55$ single places. The half-sum of these counts is $63$ occupied places. This is a count identity, not a claim to identify individual tile addresses from two distances.

\panel{An obstruction to exchanging the counts}
Let the starting site and coefficient now be arbitrary integers. The first two jumps in diagonal layers are $J=d+5e$ and $K=9d+35e$. Necessarily $10\mid9J-K$. Conversely, if this holds, take $e=(9J-K)/10$, $d=J-5e$ and $p=(d,0,0)$. Thus $(1,9)$ is possible and $(1,7)$ is not. For $(k,7k)$ one needs $5\mid k$; $k=5$ is attained at $(d,e)=(0,1)$. A prescribed mark adds the divisibility condition of the first page.

\panel{Verification and provenance}
The proofs above are self-contained. Stock Lean 4.35.0 checked the integer development: \texttt{MetricTime.recognise} gives the equivalence; \texttt{onSpoke} and \texttt{oneIndex} give the index argument; \texttt{fromRanges} and \texttt{unlabelled} handle the rows. The Euclidean interpretation and choice of calibration are separate. We recover order and consecutive indices, not elapsed seconds.

The construction and stacking question are due to Entile InStein. The Star registration and earlier counts are due to Zed; Einbow supplied the calibration and distance argument. This is a reading edition of the third working text. For related four-sphere geometry, see \cite{prior}.

\end{document}